\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Random defect energies and the low-temperature crossover in the toric code},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={toric code, random couplings, parity constraint, Poisson process, low-temperature fluctuations, Wilson loop}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25468601}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\texttt{#1}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pto}{\xrightarrow{\Prob}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Tr}{Tr}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Random defect energies and the\\low-temperature crossover in the toric code}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
The toric code on a square torus has two species of defects, each
constrained to occur in even numbers. We give the low-temperature
disorder law of the log partition function after removing the ground
state contribution. The defect energies are independent with a common
bounded density on a bounded positive interval and a positive limit at
zero. Write $V$ for the number of sites per species and $T$ for
temperature. When $VT$ tends to zero, the cheapest allowed pair controls
typical samples, while rare pairs give a mean of order $(VT)^2$ with
an explicit coefficient. At finite positive limiting $VT$, Poisson
processes of low energies determine the joint law of the temperature
curve and a macroscopic boundary loop. For diverging $VT$ the centered
curve has a Gaussian limit after division by $\sqrt{VT}$. Adding a fixed
$a>0$ to each energy moves the loop crossover to $VT e^{-a/T}$ of order
one and leaves the ground space unchanged.
\end{abstract}

\section{Two parity constraints}

A single very low defect energy need have little effect on the free
energy of a finite system. In the toric code, a defect at a vertex needs
a second vertex defect, and a defect at a face needs a second face
defect. With random energies the cost of this second defect fluctuates
from sample to sample. How much does a typical sample tell us about the
average thermal response?

We study this question directly in the ensemble of even subsets.
The same ensemble describes both the toric code and two classical
Ising rings by the duality of Nussinov and Ortiz
\cite[pp.~25--26, Eqs.~(99)--(104)]{NO}.
The results below concern fluctuations over the energies \emph{after}
computing the thermal trace. In particular, the Poisson points in the
limit record available energies, including those of sites where no
defect is thermally excited.

\subsection{Observables and assumptions}

There are $V\ge 2$ sites of each species $h=1,2$. A configuration
consists of sets $A_1,A_2\subseteq [V]=\{1,\ldots,V\}$, both of even
cardinality. Its energy for a constant $a\ge0$ is
\[
 H_a(A_1,A_2)=\sum_{h=1}^2\sum_{i\in A_h}(a+J_{hi}).
\]
The variables $J_{hi}$ are independent copies of $J$, which takes
values in $(0,J_*]$ for some $J_*<\infty$ and has a bounded density
$f$ with $\lim_{u\downarrow0} f(u)=c>0$. With Boltzmann's constant equal to one,
write
\begin{equation}\label{eq:obs}
 Y_a(T)=\log\sum_{A_1,A_2} e^{-H_a(A_1,A_2)/T},
 \qquad
 M_a(T)=\big\langle(-1)^{|A_2\cap R|}\big\rangle_{a,T}.
\end{equation}
Here and below the sum is over admissible sets and the brackets denote
the normalized Gibbs average for the given energies. The deterministic
sets $R=R_V\subseteq[V]$ satisfy $|R|/V\to\alpha\in(0,1)$. We set
$Y_a(0)=0$ and $M_a(0)=1$.

For the toric code, $V=L^2$ on an even $L\times L$ square torus.
If $F_a$ is the full quantum free energy, the fourfold multiplicity
of each defect pattern gives
\begin{equation}\label{eq:freeenergy}
 Y_a(T)=\frac{F_a(0)-F_a(T)}{T}-\log 4.
\end{equation}
For a disk of faces $R$, $M_a(T)$ is the thermal expectation of the
Pauli $Z$ loop on its boundary. Section~\ref{sec:quantum} verifies
both identifications and explains what the identical classical
spectrum leaves undetermined about the ground states.

All limits take $V\to\infty$ and deterministic $T=T_V\downarrow0$.
Write $Y=Y_0$, $M=M_0$, and put
\[
 r=VT,\qquad g(x)=\log(1+e^{-x}),\qquad p(x)=\tanh(x/2).
\]
The expected number of energies below $T$ per species is asymptotic
to $cr$. To follow a range of temperatures in the \emph{same} sample,
fix $1\le b<\infty$ and vary $t$ in $[0,b]$. All path limits use the
uniform norm on $C[0,b]$. For a point configuration $N$ on $(0,\infty)$
define, whenever the expressions converge,
\begin{equation}\label{eq:functionals}
 P_t(N)=\prod_{x\in N}p(x/t),\qquad
 B_t(N)=\sum_{x\in N}g(x/t)+\log\frac{1+P_t(N)}{2}.
\end{equation}
At $t=0$ each $g$ term is zero and each $p$ factor is one. Throughout,
$\Prob$ and $\E$ refer to disorder or its limiting law.

\subsection{Three regimes at zero floor}

\begin{theorem}\label{thm:zero}
Under the assumptions above, let $\Delta_V$ be the least positive
configuration energy at $a=0$. The following limits hold.

\smallskip
\noindent\textup{(i) Few low energies.}
If $r\to0$, then
\begin{equation}\label{eq:small}
 -r\log Y(T)-V\Delta_V\pto 0,\qquad
 V\Delta_V\Rightarrow D,\qquad
 \Prob(D>d)=\big(2e^{-cd/2}-e^{-cd}\big)^2\quad(d\ge0).
\end{equation}
The limit for $V\Delta_V$ holds independently of temperature. Moreover,
\begin{equation}\label{eq:mean}
 \E Y(T)\sim c^2r^2\int_0^\infty xg(x)\,dx,
 \qquad M(T)\pto 1 .
\end{equation}

\smallskip
\noindent\textup{(ii) The Poisson regime.}
If $r\to\lambda\in(0,\infty)$, take independent Poisson point processes
$N_1,N_R,N_C$ on $(0,\infty)$ with respective constant rates
$c\lambda$, $c\lambda\alpha$, $c\lambda(1-\alpha)$, and set
$N_2=N_R+N_C$. Jointly in $C[0,b]\times\mathbb R$,
\begin{equation}\label{eq:medium}
 \big(Y(\cdot\,T),M(T)\big)
 \ \Rightarrow\
 \left(B_\cdot(N_1)+B_\cdot(N_2),
 \frac{P_1(N_R)+P_1(N_C)}{1+P_1(N_R)P_1(N_C)}\right).
\end{equation}
The first coordinate at $t=1$ has a nonnegative law of unbounded
support.

\smallskip
\noindent\textup{(iii) Many low energies.}
If $r\to\infty$, then
\begin{equation}\label{eq:many}
 \frac{Y(T)}r\pto 2c\int_0^\infty g(x)\,dx,\qquad M(T)\pto 0.
\end{equation}
In $C[0,b]$,
\begin{equation}\label{eq:clt}
 \frac{Y(tT)-2V\E g(J/(tT))}{\sqrt r}\Rightarrow G(t),
 \qquad
 \E G(s)G(t)=2c\int_0^\infty g(x/s)g(x/t)\,dx ,
\end{equation}
where $G$ is a centered continuous Gaussian process with $G(0)=0$.
\end{theorem}

The two scales in part~\textup{(i)} are different even at the level of
orders of magnitude. Since $D>0$ almost surely and
$r\log(1/r)\to0$, $Y(T)/r^m$ tends to zero in probability for every
fixed $m>0$. The mean in \eqref{eq:mean} comes from samples with two
energies of the same species on the scale of $T$. Its coefficient
involves the logarithm $g$ because an individual such pair can make
an order-one contribution to the partition sum.

\subsection{A strictly positive floor}

\begin{theorem}\label{thm:floor}
Keep the assumptions of Section~1.1 and fix $a>0$. Put
$\rho=VT e^{-a/T}$. If $\rho\to\beta\in[0,\infty)$, then
\begin{equation}\label{eq:floor}
 Y_a(T)\pto 2\log\cosh(c\beta),\qquad
 M_a(T)\pto\frac{\cosh((1-2\alpha)c\beta)}{\cosh(c\beta)}.
\end{equation}
If $\rho\to\infty$, then $Y_a(T)/\rho\pto 2c$ and $M_a(T)\pto0$.
\end{theorem}

For $\beta>0$, the number of sites with $J_{hi}\le T$ now diverges
in probability, while each site's Boltzmann weight is at most
$e^{-a/T}$. The resulting concentration explains the deterministic
limit in \eqref{eq:floor}. At zero floor an individual site can
retain substantial weight throughout the crossover.

\subsection{Relation to earlier work}

Kitaev's construction \cite[Sec.~1]{K} gives the stars, plaquettes and
logical loops of the toric code. Nussinov and Ortiz identify the two
periodic Ising chains by matching individual bond variables and their
global constraints \cite{NO}. They also explain how the same spectrum
can coexist with different ground state order and discuss the clean
finite-size crossover \cite[pp.~6--7, 9]{NOshort}. The matching of
bond variables immediately permits site-dependent coefficients.
Bauer and Nayak include random star and plaquette strengths in their
model \cite[p.~12, Eqs.~(17)--(18)]{BN}. We work with the commuting
terms alone and positive strengths, allowing arbitrarily small
energies at $a=0$. The independence of the stabilizer ground space from
such strengths is also noted by Burte et al.~\cite[abstract]{Burte}.

For uniform energies, Iblisdir et al.~\cite[pp.~2--3, around
Eqs.~(5) and (9)]{IPAP} compute the partition function and a regional
parity probability that includes the complement. The corresponding
loop is twice the even probability minus one. Ritz-Zwilling et
al.~\cite[Eqs.~(15)--(17) and (49)]{RFSV} treat weighted plaquettes
and the flux enclosed by a loop in string-net models with vertex
violations excluded. For the quantum double, see also
\cite[Eq.~(B1) and p.~29]{RDSVF}
for the two-species factorization in the uniform $\Z_2$ case and
the discussion of site dependence. All page and equation locators here refer to the
arXiv versions listed below.

Our question concerns the disorder law obtained from these finite
products under simultaneous cooling and growth of the volume. The
parity correction to an unconstrained log partition function is
uniformly bounded. This suffices to discard it in \eqref{eq:clt}.
In \eqref{eq:medium} we keep the full correction on every bounded
energy window. In \eqref{eq:small} we use the positive sum over
excited patterns, since the parity correction cancels the leading
single-site terms. Comparing this sum at $T$ and at $1/V$ yields the
typical scale. A separate bound by sums over pairs yields the mean.

\section{Even sums and the Poisson limit}\label{sec:poisson}

\subsection{Finite products}

Set $q=e^{-a/T}$ and $u_{hi}=e^{-J_{hi}/T}$. For a list $A$ of
sites of one species, suppress $h$ and write
\[
 U^\pm(A)=\prod_{i\in A}(1\pm qu_i),\qquad
 P(A)=U^-(A)/U^+(A).
\]
The sum of the weights of even subsets of $A$ is
$(U^+(A)+U^-(A))/2$, because terms of odd degree cancel. With $I_h$
denoting all sites of species $h$, we obtain
\begin{equation}\label{eq:parity}
 Y_a(T)=\sum_{h=1}^2
 \left(\log U^+(I_h)+\log\frac{1+P(I_h)}2\right).
\end{equation}
For $M_a(T)$ the sum over species one cancels. In the numerator, every
variable $qu_i$ with $i\in R$ acquires a minus sign. With
$C=I_2\setminus R$, division by $U^+(I_2)$ in both sums gives
\begin{equation}\label{eq:loop}
 M_a(T)=\frac{P(R)+P(C)}{1+P(R)P(C)}.
\end{equation}
The formula retains the possibility that $R$ and $C$ both have odd
parity. In particular a calculation using $P(R)$ alone would lose the
global constraint.

At $a=0$ attach the point $x=J_{hi}/T$ to each site. In
\eqref{eq:parity} at temperature $tT$, $\log(1+e^{-x/t})=g(x/t)$
and $(1-e^{-x/t})/(1+e^{-x/t})=p(x/t)$. Thus the contribution of
each species is exactly $B_t$ of its point list, with $P_t$ giving the
corresponding product.

\subsection{Restriction to a bounded energy interval}

Suppose $r\to\lambda\in(0,\infty)$. Consider a deterministic list of
$n$ sites with $n/V\to\theta>0$ and fix $K>0$. The probability of a
point in $(0,K]$ is
\[
 \pi_T=T\int_0^K f(Tx)\,dx\sim cTK,
\]
where $f$ is extended by zero off its support. Hence the number of such
points has a binomial law converging to a Poisson law of mean
$c\lambda\theta K$. Given their number, the positions listed in site-index
order are independent with density $Tf(Tx)/\pi_T$ on $(0,K]$,
which converges uniformly to $1/K$. These are the count and position
laws of the restriction of a Poisson process of rate
$c\lambda\theta$. Applying this to $I_1,R,C$ gives three independent
lists because the split is deterministic.

For a fixed finite number of positive points the maps to $P_\cdot$
and $B_\cdot$ are continuous in the uniform norm, including at $t=0$.
Indeed, in a neighborhood of any such list the points have a common
strictly positive lower bound. Then $e^{-x/t}$ tends to zero uniformly
over that neighborhood as $t\downarrow0$. The empty list has
$P_t=1$ and $B_t=0$. The limiting positions avoid zero almost surely,
so conditioning on the counts gives the joint convergence of the
truncated observables. The denominator in \eqref{eq:loop} is at least
one.

\subsection{Removal of the cutoff}

For a finite list $N$ let $N^{(K)}$ be its restriction to $(0,K]$.
Since $p$ takes values in $[0,1]$ and $1-p(y)\le 2e^{-y}$,
telescoping the product gives
\begin{align}
 \norm{P_\cdot(N)-P_\cdot(N^{(K)})}_\infty
 &\le 2\sum_{x\in N,\ x>K}e^{-x/b},\label{eq:ptail}\\
 \norm{B_\cdot(N)-B_\cdot(N^{(K)})}_\infty
 &\le 3\sum_{x\in N,\ x>K}e^{-x/b}.\label{eq:btail}
\end{align}
For the second line we used $g(y)\le e^{-y}$ and the Lipschitz
constant one for $\log(1+z)$ on $[0,1]$. For up to $V$ sites, the
expected sum on the right without its prefactor is at most
\[
 VT\int_K^\infty e^{-x/b}f(Tx)\,dx
 \le r\norm{f}_\infty b e^{-K/b}.
\]
For a Poisson process of rate $\eta$ the corresponding expectation
equals $\eta b e^{-K/b}$, by the mean count formula first for step
functions and then by approximation. In particular the infinite sums
of the majorants are finite almost surely. Applying
\eqref{eq:ptail}--\eqref{eq:btail} between successive cutoffs proves
uniform convergence to continuous paths.

The function $(u,v)\mapsto(u+v)/(1+uv)$ has both partial derivatives
bounded by one in absolute value on $[0,1]^2$. Thus all truncation
errors in \eqref{eq:medium} tend to zero in mean norm uniformly for
large $V$ and also for the proposed limit. Applying bounded Lipschitz
test functions and then taking $K\to\infty$ proves
\eqref{eq:medium}. Each truncated $B_1$ is the logarithm of an even
partition sum containing the empty set, hence is nonnegative. If $N_1$
has at least $m$ points in $(0,1]$, then
$B_1(N_1)\ge m g(1)-\log2$. This event has positive probability for
every $m$, proving the support assertion of Theorem~\ref{thm:zero}(ii).

\section{Activation and the disorder mean}\label{sec:rare}

\subsection{The cheapest allowed pair}

Write $J_{h,(1)}\le J_{h,(2)}$ for the two smallest energies of
species $h$. Positivity and the two evenness constraints give
\begin{equation}\label{eq:gap}
 \Delta_V=\min_{h=1,2}\big(J_{h,(1)}+J_{h,(2)}\big).
\end{equation}
The count and position argument in Section~\ref{sec:poisson} at
temperature $1/V$ shows that the points $VJ_{hi}$ on bounded intervals
converge to independent rate-$c$ Poisson processes for the two species.
The probability of fewer than two points in $(0,K]$ for either given
species tends to $(1+cK)e^{-cK}$. Taking $K\to\infty$ therefore gives
joint convergence of the first two order statistics of each list.

In one process the first two arrival times sum to $2E_1+E_2$,
where $E_1,E_2$ are independent exponentials of rate $c$. For $d\ge0$
its survival probability is
\[
 e^{-cd/2}+\int_0^{d/2}ce^{-cx}e^{-c(d-2x)}\,dx
 = 2e^{-cd/2}-e^{-cd}.
\]
The minimum of the two independent sums has the squared survival
probability in \eqref{eq:small}. In particular $D_V=V\Delta_V$
converges in law to $D$ with $\Prob(D>0)=1$.

\subsection{The entire excited sum on the activation scale}

Now let $r\to0$. Write $W(T)=e^{Y(T)}-1$ for the sum over all
nonempty patterns. Counting these patterns by the size of the whole
configuration space would introduce a large entropy factor. Instead
compare each weight with its value at $1/V$. For $r<1$, an excited
pattern of energy $E\ge\Delta_V$ satisfies
\[
 e^{-E/T}=e^{-VE}\exp\big(-(1/r-1)VE\big)
 \le e^{-VE}\exp\big(-(1/r-1)D_V\big).
\]
Retaining a cheapest pattern for a lower bound and summing for the
upper bound gives
\[
 e^{-D_V/r}\le W(T)\le e^{-(1/r-1)D_V}W(1/V).
\]
By Theorem~\ref{thm:zero}(ii) with $\lambda=1$, $W(1/V)$ is tight.
The lower bound $W(1/V)\ge e^{-D_V}$ controls the other tail of its
logarithm. Thus $\log W(1/V)=O_{\Prob}(1)$, and
\[
 (1-r)D_V-r\log W(1/V)\le -r\log W(T)\le D_V.
\]
It follows that $-r\log W(T)=D_V+o_{\Prob}(1)$. Since $D>0$ almost
surely, $W(T)\to0$ in probability, so
$Y(T)/W(T)=\log(1+W(T))/W(T)\to1$ in probability. This proves
\eqref{eq:small}.

\subsection{Why the mean is quadratic}

Let $\mathcal E$ consist of all unordered pairs of distinct sites
within one species, taken over both species. For $e=\{i,j\}$ with
the species implicit, set $w_e=u_i u_j$. Then
\begin{equation}\label{eq:sandwich}
 \log\left(1+\sum_{e\in\mathcal E}w_e\right)
 \le Y(T)\le \sum_{e\in\mathcal E}\log(1+w_e).
\end{equation}
The lower bound keeps the empty pattern and every two-site pattern.
For the upper bound choose one pairing within each species of every
even pattern. The resulting set of pairs identifies the pattern by
its union and has the same weight. Its term occurs in the expansion
of $\prod_{e\in\mathcal E}(1+w_e)$, which also allows overlapping
pairs.

Order the pairs arbitrarily. If the preceding weights sum to $s$,
the difference between the two increments on the right and left of
\eqref{eq:sandwich} is
\[
 \log(1+w)-\log\left(1+\frac{w}{1+s}\right)
 =\log\left(1+\frac{sw}{1+s+w}\right)\le sw .
\]
Consequently the total error is at most $\sum_{e<e'}w_e w_{e'}$.
Two distinct pairs share one site or are disjoint. There are
$O(V^3)$ and $O(V^4)$ choices, respectively. Independence,
$\E u_i\le T\norm f_\infty$ and $\E u_i^2\le\E u_i$ bound the
expected error by $O(r^3+r^4)=o(r^2)$.

There are $2\binom V2=V(V-1)$ pairs. Rescaling their two energies
gives
\[
 \frac{1}{r^2}\E\sum_{e\in\mathcal E}\log(1+w_e)
 =\left(1-\frac1V\right)
 \int_0^\infty\!\!\int_0^\infty
 g(x+y)f(Tx)f(Ty)\,dx\,dy .
\]
The integrand is bounded by $\norm f_\infty^2e^{-x-y}$. Dominated
convergence and integration along $x+y=z$ give the coefficient
$c^2\int_0^\infty z g(z)\,dz$ in \eqref{eq:mean}. Finally
$1-P(I_2)\le2\sum_{i\in I_2}u_i$ has expectation $O(r)$.
Both $P(R)$ and $P(C)$ lie between $P(I_2)$ and one, proving the
loop assertion by \eqref{eq:loop}.

\section{Gaussian fluctuations for many low energies}

Suppose $r\to\infty$. The independent sum
\[
 S(t)=\sum_{h=1}^2\sum_{i=1}^V g(J_{hi}/(tT))
\]
satisfies $0\le S(t)-Y(tT)\le2\log2$ for all $t\in[0,b]$ by
\eqref{eq:parity}. It suffices to prove the assertions about $Y$
for $S$, including tightness of the centered process.

\subsection{Mean and finite-dimensional laws}

For $0<t\le b$ the single-site mean is
\[
 \mu_T(t)=T\int_0^\infty g(x/t)f(Tx)\,dx=O(T).
\]
By dominated convergence $\mu_T(1)/T\to c\int_0^\infty g(x)\,dx$.
For $X(t)=(S(t)-\E S(t))/\sqrt r$, independence gives
\[
 \E X(s)X(t)
 =2\int_0^\infty g(x/s)g(x/t)f(Tx)\,dx
   -\frac{2}{T}\mu_T(s)\mu_T(t).
\]
The product of means contributes $O(T)$ and $g(x/t)\le e^{-x/b}$.
Thus the covariance converges to \eqref{eq:clt}. Bounded variance of
$X(1)$ proves the first limit of \eqref{eq:many} by Chebyshev's
inequality.

For any fixed linear combination of times, each independent centered
summand of the corresponding linear combination of $X$ is bounded by
a constant times $1/\sqrt r$, because $g\le\log2$. This implies the
Lindeberg condition. The Lindeberg central limit theorem applies when
the limiting variance is positive. If it vanishes, Chebyshev's
inequality gives convergence to zero. The Cram\'er--Wold theorem now
gives the centered Gaussian finite-dimensional laws.

The centering in \eqref{eq:clt} keeps the actual single-site mean.
The leading asymptotic for $\mu_T(1)$ above controls the error in
$2V\mu_T(1)$ to $o(r)$. The fluctuation scale requires an
$o(\sqrt r)$ error to make a deterministic replacement without
changing the limit.

\subsection{Tightness down to zero temperature}

For $t>0$ the derivative of a summand of $S$ is $-y g'(y)/t$ with
$y=J_{hi}/(tT)$. Differentiation under expectation on any compact
subinterval of $(0,b]$ follows from boundedness of $y g'(y)$.
Using independence and substituting $J=tTy$ gives
\[
 \E |X'(t)|^2\le
 \frac{2V}{rt^2}\,tT\norm f_\infty
 \int_0^\infty y^2g'(y)^2\,dy
 =\frac{2\norm f_\infty}{t}
 \int_0^\infty y^2g'(y)^2\,dy .
\]
The integral is finite since $g'(y)=-1/(1+e^y)$. Raising the
bound to the power $3/4$ and integrating in $t$ yields a uniform
bound on $\E\int_0^b |X'(t)|^{3/2}\,dt$. H\"older's inequality gives
\[
 |X(t)-X(s)|\le |t-s|^{1/3}
 \left(\int_0^b|X'(u)|^{3/2}\,du\right)^{2/3}.
\]
This first holds for $s,t>0$ and extends to zero by continuity of the
finite sums and their means. Since $X(0)=0$, Markov's inequality and
Arzel\`a--Ascoli give tightness in $C[0,b]$. Every subsequential
limit has the same Gaussian finite-dimensional laws, which determine
the law on continuous paths. The uniform parity bound transfers the
limit to \eqref{eq:clt}.

\subsection{Decay of the loop}

For $x>0$ put $\ell(x)=-\log p(x)$. It is positive, grows only
logarithmically at zero and decays exponentially at infinity, so
$\ell$ and $\ell^2$ are integrable. For $A=R$ or $C$, let
$\theta=\lim |A|/V$. Then
\[
 \frac{\E[-\log P(A)]}{r}
 =\frac{|A|}{V}\int_0^\infty \ell(x)f(Tx)\,dx
 \longrightarrow c\theta\int_0^\infty\ell(x)\,dx>0.
\]
The variance of $-\log P(A)/r$ is at most
$|A|T\norm f_\infty\int_0^\infty\ell(x)^2\,dx/r^2=O(1/r)$.
Both products therefore vanish in probability.
Equation~\eqref{eq:loop} completes Theorem~\ref{thm:zero}.

\section{Concentration with a positive floor}

\begin{proof}[Proof of Theorem~\ref{thm:floor}]
For a list $A$ equal to $I_1,I_2,R$ or $C$, write
$\theta=\lim |A|/V$ and $Z_A=q\sum_{i\in A}u_i$, where
$q=e^{-a/T}$ and $\rho=rq$. Rescaling the one-site integral gives
\[
 \E Z_A=\rho\frac{|A|}{V}\int_0^\infty e^{-x}f(Tx)\,dx
        =\rho(c\theta+o(1)),\qquad
 \Var Z_A\le q^2|A|\E u_i^2=O(\rho q).
\]
Since $q\to0$, the inequalities
$|\log(1\pm z)\mp z|\le 2z^2$ for $0\le z\le1/2$ give eventually
\[
 |\log U^\pm(A)\mp Z_A|\le 2q^2\sum_{i\in A}u_i^2,
 \qquad
 \E\left[2q^2\sum_{i\in A}u_i^2\right]=O(\rho q).
\]

If $\rho\to\beta<\infty$, we obtain
$\log U^\pm(A)\to\pm c\theta\beta$ in probability.
The even sum of each full species thus tends to $\cosh(c\beta)$
and $P(A)$ tends to $e^{-2c\theta\beta}$. For $R,C$, substitution
in \eqref{eq:loop} gives
\[
 \frac{e^{-2c\alpha\beta}+e^{-2c(1-\alpha)\beta}}
      {1+e^{-2c\beta}}
 =\frac{\cosh((1-2\alpha)c\beta)}{\cosh(c\beta)} .
\]
This includes $\beta=0$.

If $\rho\to\infty$, the normalized variance of $Z_A/\rho$ is
$O(1/r)$ and the mean bound for the normalized expansion error is
$O(q)$. Thus $\log U^\pm(A)/\rho\to\pm c\theta$ in probability.
The corrections in \eqref{eq:parity} stay bounded, yielding
$Y_a(T)/\rho\to2c$. Since $\log P(A)/\rho\to -2c\theta$ and both
regions have positive limiting fractions, \eqref{eq:loop} tends to
zero in probability.
\end{proof}

\section{The toric code and the two classical rings}\label{sec:quantum}

Consider the periodic square lattice of even side $L\ge4$, with
$V=L^2$ vertices, $V$ faces and a spin-$1/2$ on each of the $2V$
edges. Let $S_{1i}$ be the product of Pauli $X$ operators on the
four edges incident to vertex $i$, and $S_{2i}$ the product of
Pauli $Z$ operators on the boundary of face $i$. On the full spin
space define
\[
 \mathcal H_a=\sum_{h=1}^2\sum_{i=1}^V
 (a+J_{hi})\frac{1-S_{hi}}{2},
 \qquad
 F_a(T)=-T\log\Tr e^{-\mathcal H_a/T}.
\]
We give the finite-volume argument to specify the trace, the loop
and the role of positivity. The classical comparison is the weighted
form of the duality in \cite{NO,NOshort}.

\begin{proposition}\label{prop:order}
For fixed $J_{hi}\in(0,J_*]$ and $a\ge0$, each pair of even defect
sets occurs in a joint eigenspace of dimension four, with energy
$H_a(A_1,A_2)$. There are no other patterns. The ground projector
$P_0$ is independent of all the energies, $F_a(0)=0$, and the gap
is $2a+\Delta_V$ with $\Delta_V$ from \eqref{eq:gap}. The relation
\eqref{eq:freeenergy} holds. If $R$ is a disk of faces,
$M_a(T)$ is the Gibbs expectation of $\prod_{e\in\partial R} Z_e$.

For every operator $O$ supported in a disk with a one-lattice-spacing
collar still in a contractible patch, $P_0 O P_0$ is a scalar
multiple of $P_0$. No sequence of ground vectors on growing tori
can be prepared exactly from product states by local unitary
circuits of uniformly bounded depth and gate range. Two classical
nearest-neighbor Ising rings on the torus have the same spectrum
with multiplicities and have locally distinguishable product
ground states.
\end{proposition}

\begin{proof}
A star and a face have either zero or two edges in common, so the
operators commute. For any set of vertices the product of its stars
has $X$ support on the cut between the set and its complement.
Connectedness implies that only the empty and full sets give the
identity. The dual graph gives the same assertion for faces. In a
mixed product, nonempty $X$ or $Z$ support forces a nonidentity Pauli
matrix on some edge, even if both supports meet there. Thus the only
scalar products of the generators are the four choices of an empty or
full set of each species. All four give the identity.

For a prescribed sign list $\sigma_{hi}\in\{-1,1\}$ the projector is
$\prod_{h,i}\tfrac{1}{2}(1+\sigma_{hi}S_{hi})$. Its trace receives contributions
only from those four products since all other Pauli strings have
trace zero. The factor $2^{-2V}$ cancels the Hilbert space dimension,
and the trace is
\[
 \left(1+\prod_i\sigma_{1i}\right)
 \left(1+\prod_i\sigma_{2i}\right).
\]
It equals four precisely when each species has an even number of minus
signs. These signs form the sets $A_h$. Positivity selects the
all-plus pattern as the ground space, and minimizing among the
remaining patterns gives the gap. Summing the trace now gives
\eqref{eq:freeenergy}. Interior edges cancel in the product of the
face operators over $R$, leaving exactly the boundary loop. Its sign
is $(-1)^{|A_2\cap R|}$, which proves the loop identity.

For the compression statement expand $O$ in Pauli strings. A string
anticommuting with any generator has zero compression because every
generator fixes the ground space. For a string commuting with all
generators, write its $Z$ support on primal edges and its $X$ support
on the crossing dual edges, counting a Pauli $Y$ in both supports.
Commutation with the stars makes the primal support a cycle modulo
two, and commutation with the faces makes the dual support a cycle
modulo two. Both cycles lie in a contractible patch by the collar
assumption. Each therefore bounds a sum of elementary faces of the
corresponding lattice modulo two. The string is a product of
plaquettes and stars up to a scalar phase. This proves the claim by
linearity.

Suppose a circuit $U$ of uniformly bounded depth and range maps a
product vector to a ground vector $\psi$. The one-site projections
onto its input factors have a one-dimensional common range. Their
conjugates $Q_i$ by $U$ still have this property and all fix $\psi$.
Each conjugate is supported within a uniformly bounded distance of
its site, hence in a disk of the required type for large $L$. Scalar
compression and $\langle\psi,Q_i\psi\rangle=1$ give
$P_0Q_iP_0=P_0$. Since $1-Q_i$ is a projection, every ground vector
is fixed by $Q_i$. This contradicts the rank-four ground space.
The argument also works with fixed product ancillas in the target,
by compressing local operators first against their product vector.

Finally order the vertices along a nearest-neighbor cycle traversing
successive rows in alternating directions. Even $L$ lets the last
row close to the first across the periodic seam. Do the same on the
dual lattice for the faces. On each cycle use classical spins
$\tau_{hi}\in\{-1,1\}$, and replace $S_{hi}$ by
$\tau_{hi}\tau_{h,i+1}$ in the cyclic ordering, carrying along the
site's weight. The bond signs multiply to one. Given any admissible
signs, a choice of the initial spin uniquely propagates around the
cycle and returns consistently. There are two choices per species,
so every pattern has multiplicity four. The two uniform spin choices
on either ring are distinguished by reading a single spin.
\end{proof}

The projection argument concerns exact circuits. For bounds on the
time needed to generate topological order under local Hamiltonian
evolution see Bravyi, Hastings and Verstraete \cite[pp.~3--4]{BHV}.
The toric code also has noncontractible primal $Z$ and dual $X$ loops
crossing once. They commute with all generators and anticommute with
one another. Cutting either loop open creates violations only at its
two endpoints, at energy at most $2(a+J_*)$ above the ground space.

Under the random law of Section~1.1, \eqref{eq:small} gives a gap
tending to zero in probability at $a=0$, with its distribution on
the scale $1/V$ specified by $D$. At fixed $a>0$ the gap is at
least $2a$. Linear interpolation of the weights to any constant
$w>0$ keeps it at least $2\min(a,w)$. These statements concern this
commuting family and give no perturbative stability estimate at zero
floor. The thermal crossover detects the pair constraints and the
distribution of low energies. The identical spectrum of the rings
explains why the structure of the ground vectors requires a separate
argument.

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{9}
\small\raggedright

\bibitem{BN}
B.~Bauer and C.~Nayak.
Area laws in a many-body localized state and its implications for
topological order.
\emph{J. Stat. Mech. Theory Exp.} \textbf{2013} (2013), P09005.
\arxiv{1306.5753v2}.
\doi{10.1088/1742-5468/2013/09/P09005}.

\bibitem{BHV}
S.~Bravyi, M.~B.~Hastings and F.~Verstraete.
Lieb--Robinson bounds and the generation of correlations and
topological quantum order.
\emph{Phys. Rev. Lett.} \textbf{97} (2006), 050401.
\arxiv{quant-ph/0603121}.
\doi{10.1103/PhysRevLett.97.050401}.

\bibitem{Burte}
A.~Burte, K.~Das Agarwal, L.~G.~C.~Lakkaraju and A.~Sen De.
Disorder-induced quantum Fisher information in topological quantum
systems. Preprint (2026).
\arxiv{2609.30142v1}.
\doi{10.48550/arXiv.2609.30142}.

\bibitem{IPAP}
S.~Iblisdir, D.~P\'erez-Garc\'ia, M.~Aguado and J.~Pachos.
Scaling law for topologically ordered systems at finite temperature.
\emph{Phys. Rev. B} \textbf{79} (2009), 134303.
\arxiv{0806.1853v2}.
\doi{10.1103/PhysRevB.79.134303}.

\bibitem{K}
A.~Yu.~Kitaev.
Fault-tolerant quantum computation by anyons.
\emph{Ann. Phys.} \textbf{303} (2003), 2--30.
\arxiv{quant-ph/9707021}.
\doi{10.1016/S0003-4916(02)00018-0}.

\bibitem{NO}
Z.~Nussinov and G.~Ortiz.
A symmetry principle for topological quantum order.
\emph{Ann. Phys.} \textbf{324} (2009), 977--1057.
\arxiv{cond-mat/0702377v5}.
\doi{10.1016/j.aop.2008.11.002}.

\bibitem{NOshort}
Z.~Nussinov and G.~Ortiz.
Sufficient symmetry conditions for topological quantum order.
\emph{Proc. Natl. Acad. Sci. USA} \textbf{106} (2009), 16944--16949.
\doi{10.1073/pnas.0803726105}. We cite the revised preprint
\emph{Symmetry and topological order}, \arxiv{cond-mat/0605316v3}
(2014).

\bibitem{RDSVF}
A.~Ritz-Zwilling, B.~Dou\c{c}ot, S.~H.~Simon, J.~Vidal and
J.-N.~Fuchs.
Partition function of the Kitaev quantum double model.
\emph{Phys. Rev. B} \textbf{113} (2026), 165106.
\arxiv{2509.10876v2}.
\doi{10.1103/vqlz-4rtz}.

\bibitem{RFSV}
A.~Ritz-Zwilling, J.-N.~Fuchs, S.~H.~Simon and J.~Vidal.
Finite-temperature properties of string-net models.
\emph{Phys. Rev. B} \textbf{110} (2024), 155147.
\arxiv{2406.19713v2}.
\doi{10.1103/PhysRevB.110.155147}.

\end{thebibliography}
\end{document}